\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.92in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\diss}{\operatorname{diss}}

\title{A sharp nesting deficit for independent and dissociation sets in subcubic graphs}
\author{Zackary Loevseth}
\date{26 December 2026}
\usepackage[hidelinks]{hyperref}
\begin{document}
\maketitle
\begin{abstract}\normalsize
For a graph $G$, let $b(G)$ be the maximum independence number of a subgraph induced by a maximum-cardinality dissociation set. The nesting deficit $g(G)=\alpha(G)-b(G)$ measures whether an independent set of maximum cardinality can lie within a maximum dissociation set. We establish that over two-connected triangle-free subcubic simple graphs of order $n\geq6$, its maximum is $\lfloor(3n-7)/10\rfloor$, except at order seven, where it is zero. The same sharp maximum holds for bipartite graphs in this class. An incidence argument gives the upper bound, while a repeating three-row construction, a rigidity identity, and small exact attachment tables prove attainment at every order. We also characterize the deficit for a once-subdivided graph with all host degrees two or three in terms of a maximum packing of mutually nonadjacent induced paths. Exact finite graph data and computer-assisted checks accompany the all-orders construction.
\end{abstract}

\section{Introduction and notation}

All graphs are finite, simple and undirected. A graph is subcubic if its maximum degree is at most three, triangle-free if it has no triangle, and two-connected if it has at least three vertices and remains connected after deletion of any single vertex. An independent set induces no edges. A dissociation set induces a graph of maximum degree at most one. Write $a=\alpha(G)$ and $d=\diss(G)$ for their respective maximum cardinalities. We define
\[
 b=b(G)=\max\{\alpha(G[D]):|D|=d,\ \Delta(G[D])\leq1\},
 \qquad g=g(G)=a-b.
\]
There is a maximum independent set contained in some maximum dissociation set if and only if $g=0$.

Every component of $G[D]$ is an isolated vertex or an edge. Hence
\[
\alpha(G[D])=|D|-|E(G[D])|.
\]
Thus the definition of $b$ requires minimizing the number of induced edges over \emph{all} cardinality-maximizing dissociation sets. Maximizing the number of isolates among maximum dissociation sets is the equivalent tie-break used by Bock, Pardey, Penso and Rautenbach \cite{bock}; the criterion itself is not a novelty claim.

Li, Yang, Xu and Jin \cite[Theorem 1.2]{li} give the numerical comparison $12\alpha(G)\geq7\diss(G)-2$ for connected triangle-free subcubic graphs. Their comparison does not assert containment of an entire maximum independent set in a maximum dissociation set. Their equality analysis in Theorem 7.1 has related non-nesting instances, with nontrivial minimum-order examples involving bridges between cycles and therefore outside our two-connected class. We study the distinct extremal problem for the deficit defined above. We do not claim to settle the source paper's equality-classification questions.

\begin{theorem}\label{thm:main}
For every integer $n\geq6$, the maximum of $g(G)$ over two-connected triangle-free subcubic simple graphs with $n$ vertices is
\[
 M(n)=\begin{cases}
 0,&n=7,\\
 \lfloor(3n-7)/10\rfloor,&n\ne7.
 \end{cases}
\]
The same maximum holds after restricting the class to bipartite graphs.
\end{theorem}

The result is a computer-assisted extremal theorem with an all-orders proof: the finite data consist of explicit local attachment graphs on at most nineteen vertices and small witnesses on at most seventeen vertices. Their exact subset checks do not restrict the order of the graphs covered by the upper bound or the repeating construction.

\section{A six-cycle obstruction and the finite census}

Already $C_6$ refutes universal nesting. Three disjoint edges bound its independence number by three, and alternate vertices attain this. Any dissociation set avoids three consecutive selected vertices; partitioning into two triples bounds its size by four. The cyclic word $110110$ attains four. If four vertices are selected, the two omitted vertices separate them into runs of length at most two, so both runs have length two. Every optimum induces two disjoint edges. Consequently $(a,d,b,g)=(3,4,2,1)$. This elementary example follows from the usual cycle formulas and the forced optimal patterns.

For context, the exact census of qualifying isomorphism classes through order twelve is given in Table~\ref{tab:census}. Of the 1,970 classes, 933 have positive deficit. Among 296 bipartite classes, 223 have positive deficit, and among 31 cubic classes, nine do. The subclasses overlap.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\hline
Order & Classes & $g=0$ & $g=1$ & $g=2$\\
\hline
6 & 5 & 3 & 2 & 0\\
7 & 8 & 8 & 0 & 0\\
8 & 23 & 14 & 9 & 0\\
9 & 48 & 34 & 11 & 3\\
10 & 148 & 73 & 63 & 12\\
11 & 399 & 240 & 144 & 15\\
12 & 1,339 & 665 & 517 & 157\\
\hline
Total & 1,970 & 1,037 & 746 & 187\\
\hline
\end{tabular}
\caption{Exact census by isomorphism class, with no larger deficit in this order range.}\label{tab:census}
\end{table}

For coverage, two generation routes were used. One starts with cycles and adjoins open ears or missing edges. Every two-connected graph can be obtained this way: a component outside a current two-connected subgraph has at least two distinct attachment vertices or its sole attachment is a cut vertex. Add a path through that outside component between two distinct attachments, then add remaining edges after all vertices are present. In the subcubic case each endpoint must have degree two before the addition. A direct edge is allowed only between nonadjacent endpoints without a common neighbor, and an ear with one new internal vertex is forbidden when the endpoints are adjacent; longer ears cannot create triangles. These operations preserve the target constraints. The generator removes isomorphic copies by ordered neighbor-count refinement and exhaustive individualization, choosing the least resulting adjacency word. The second list comes from \texttt{geng} of nauty 2.9.3. The lists were compared via explicit isomorphisms.

Optimization uses two distinct exact methods. Direct enumeration examines every subset inducing maximum degree at most one, and records the largest lexicographic pair $(|D|,|D|-|E(G[D])|)$ together with the largest edgeless size. A second method counts dissociation sets by their cardinality and number of components using a recurrence: at a residual vertex $v$, omit $v$, select $v$ alone and remove its closed neighborhood, or select an edge $vw$ and remove the union of the two closed neighborhoods. These disjoint cases are determined by the component containing $v$ (or its absence). The empty residual graph contributes one outcome of size zero with zero components. The two routes agree, including witness and tie data.

An independent audit further checked containment directly by downward closure of the family of all cardinality-maximizing dissociation sets, then sought its largest independent member. This reproduced the census without using the component formula. The census motivates the extremal problem but is not used to extrapolate Theorem~\ref{thm:main}.

\section{The universal upper bound}

\begin{lemma}\label{lem:upper}
Every graph on $n$ vertices with all degrees two or three satisfies
\[
10g+7(d-a)\leq3a+2d\leq3n.
\]
If $n\geq6$ its deficit is at most $\lfloor(3n-7)/10\rfloor$.
\end{lemma}
\begin{proof}
Let $I$ be a maximum independent set and $D$ be a maximum dissociation set. Partition the relevant vertices as
\[
 Z=I\cap D,\quad X=D\setminus I,\quad R=V(G)\setminus(I\cup D).
\]
Write $e(P,Q)$ for the number of edges between disjoint vertex sets $P,Q$. Since $I$ is independent, all edges incident with $Z$ go to $X$ or $R$. At most one edge per vertex of $X$ can go to $Z$, because $X\cup Z=D$ is dissociating. The degree interval therefore gives
\[
2|Z|\leq e(Z,X)+e(Z,R)\leq|X|+3|R|.
\]
Add $2|X|$ to obtain $2d\leq3(|X|+|R|)=3(n-a)$. Also $2b\geq d$ since each component of $G[D]$ has at most two vertices. Thus
\[
10g+7(d-a)=3a+7d-10b\leq3a+2d\leq3n.
\]
If $d=a$, a maximum independent set is itself a maximum dissociation set and $g=0$. Otherwise $d-a\geq1$, giving the integer bound.
\end{proof}

A two-connected subcubic graph has all degrees two or three, so Lemma~\ref{lem:upper} applies to the class of Theorem~\ref{thm:main}.

The order $n=7$ is exceptional. If a qualifying graph had $g>0$, then
\[
 a+1\leq d\leq2b\leq2a-2,\qquad 3a+2d\leq21,
\]
forcing $a=3,d=4$. Let $I$ be a maximum independent triple. Every outside vertex must have at least two neighbors in $I$, since adjoining an outside vertex with at most one neighbor would produce a maximum dissociation set containing $I$. Any two of the four outside vertices share a neighbor in $I$, and triangle-freeness therefore forbids adjacency between them. They form an independent four-set, a contradiction. The bipartite class at this order is nonempty, since duplicating a vertex of $C_6$ and joining the copy to the same two neighbors produces a qualifying graph. This establishes $M(7)=0$ in both classes.

\section{Construction of extremal graphs}

\subsection{The repeating core and attachments}

For integers $k\geq1$ and $u\in\{0,1\}$ define a core as follows. In column $j$ ($1\leq j\leq k$), take three row vertices $x_{j,1},x_{j,2},x_{j,3}$ and a hub $h_j$. Join the hub to each row vertex in its column by a path of length two, and join $x_{j,i}$ to $x_{j+1,i}$ by a path of length two for each $j<k$ and $1\leq i\leq3$. Each such path has a fresh internal vertex. If $u=1$ add one vertex adjacent directly to all three first-column row vertices. The core has $10k-3+u$ vertices. Its right terminals are $x_{k,i}$.

Take a disjoint graph $F$ on $m$ vertices with three designated marks $p_1,p_2,p_3$ and add the three edges $x_{k,i}p_i$. Only when $F$ is a singleton do marks coincide. The attachments are given explicitly in Appendix~\ref{app:lists} and in the accompanying data files. For each nonsingleton attachment, completing the attachment with a new vertex adjacent to all three marks produces a simple two-connected bipartite graph with all degrees two or three; this is one of the finite local checks below. In particular all marks are distinct and lie in the same part of its bipartition.

We verify the general connectivity. Temporarily complete the core with a vertex $z$ adjacent to the three right terminals. For $k=1$ the resulting graph without the optional left vertex has three internally disjoint paths between its hub and $z$. For $k\geq2$, before the subdivisions the first two rows and the spokes at the end hubs form a cycle. Adjoin each internal hub along a path between those two rows. Then adjoin the third row as a path between the end hubs, and add the as yet unused hub-to-row edges. The addition of a path between distinct existing vertices preserves two-connectivity, as the two remnants still attach to the old graph after an internal deletion. Extra edges, edge subdivisions of a two-connected graph, and adjoining an extra vertex at three distinct existing neighbors also preserve two-connectivity. This proves the claim for the completed core with or without the optional left vertex. It also has all degrees two or three. For a singleton attachment this is the assembled graph.

For a nonsingleton $F$, remove $z$ and the auxiliary completion vertex of $F$, and join the three surviving neighbors on each side in pairs. Before any further deletion, each side is connected by two-connectivity of the completed graph. If a further vertex is deleted on one side, each surviving component on that side contains at least one surviving neighbor of its removed completion vertex; otherwise the corresponding completed graph would have been disconnected upon that further deletion. Each surviving component thus connects by a joining edge to the intact other side. This proves two-connectivity of the assembled graph. The terminals can be placed opposite the marks in a bipartition because the hub and row vertices form one part on the core side. The completed construction is simple and bipartite, hence triangle-free, and all degrees are two or three, including the case $k=1,u=0$.

\subsection{Core rigidity}

Let $B$ be the $4k$ hub and row vertices, and $U$ be all other core vertices. For any dissociation set $T$ of the core alone let $c(v)$ count the neighbors of $v\in B$ that lie in $T\cap U$. Let $\epsilon$ be 1 if the optional extra vertex is present and selected, and 0 if not. Assign costs $1-c(v)$ to selected vertices of $B$ and $3-c(v)$ to unselected ones. All costs are nonnegative by feasibility and the degree bound. Counting each selected middle vertex of $U$ twice and the optional vertex three times gives the exact identity
\begin{equation}\label{eq:cost}
2(6k-|T|)=\epsilon+
\sum_{v\in B\cap T}(1-c(v))+
\sum_{v\in B\setminus T}(3-c(v)).
\end{equation}

\begin{lemma}\label{lem:core}
The core has a unique maximum dissociation set of size $6k$, consisting of every row vertex and every middle vertex on a hub path. It induces $3k$ disjoint edges. Moreover, if at most one right terminal is paired by an edge \emph{within the core} in a dissociation set $T$, then $|T|\leq6k-2$.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:cost} implies the upper bound $6k$. The described set attains it. At equality every cost vanishes and the optional vertex is not selected. Each first-column row vertex must be selected, since otherwise it has at most two selected neighbors and positive cost. Its hub cannot be selected: a zero-cost selected hub requires a selected spoke middle, which would see both endpoints selected. The hub is therefore unselected, with every spoke middle selected by zero cost. The row vertices are paired to these middles, so no horizontal middle leaving that column is selected. Repeat this argument at each subsequent column: the incoming horizontal middles were unselected, so an omitted row vertex would again have too few selected neighbors. This forces the displayed selection uniquely.

Next suppose at most one last-column terminal is paired inside the core, and $|T|\geq6k-1$. Each of the at least two other terminals has cost at least one, whether isolated and selected or unselected with degree at most two. The total cost in \eqref{eq:cost} is at most two. Hence exactly two such costs are one, with zero cost everywhere else and the optional vertex absent from $T$. Propagation through all columns before the last again gives unselected incoming horizontal middles. When $k=1$ these middles are absent and the optional vertex is unselected. An unselected terminal would now have at most one selected neighbor, so would cost at least two, impossible. All three terminals are selected. The zero-cost last hub then forces all three spoke middles selected just as before, pairing every terminal, a contradiction.
\end{proof}

\subsection{Local attachment data and gluing}

For an attachment $F$, let $P=\{p_1,p_2,p_3\}$, $d_0=\diss(F-P)$ and $b_0=b(F-P)$, with both values zero for the empty graph. Let $d_{12},d_{23},d_{31}$ denote dissociation numbers in $F$ after removing the respective pairs of marks. Table~\ref{tab:caps} gives the finite data.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr}
\hline
$m$ & $a(F)$ & $d(F)$ & $d_0$ & $b_0$ & $d_{12},d_{23},d_{31}$\\
\hline
1 & 1 & 1 & 0 & 0 & 0, 0, 0\\
8 & 5 & 5 & 4 & 2 & 4, 4, 4\\
12 & 7 & 7 & 6 & 3 & 6, 6, 6\\
13 & 8 & 8 & 7 & 4 & 7, 7, 7\\
15 & 9 & 9 & 8 & 4 & 8, 8, 8\\
16 & 10 & 10 & 9 & 5 & 9, 9, 9\\
19 & 11 & 11 & 10 & 5 & 10, 10, 10\\
\hline
\end{tabular}
\caption{Exact marked attachment data. For the singleton all three marks are the one vertex.}\label{tab:caps}
\end{table}

The finite calculations are explicit: for each graph, enumerate every subset of vertices, discard any subset containing two induced edges with a common endpoint, and maximize $(|S|,|S|-|E(F[S])|)$ lexicographically. Retain also the largest size of an edgeless subset. Repeat the same optimization subject to each listed deletion by excluding subsets containing a deleted mark. This enumerates every subset for every table entry; the largest graph has only nineteen vertices. The companion files include exact edge lists, a direct subset-checking program and an independent recursive calculation using the component recurrence of Section~2. Each nonsingleton attachment with its mark-completion vertex is also checked by graph traversal for bipartiteness and connectivity after every single-vertex deletion.

For the assembled graph $G$, consider first the unique core optimum and combine it with an optimum of $F-P$. This gives a dissociation set of size $6k+d_0$ with no induced cross edge. Every feasible set restricts to a core dissociation set and an attachment dissociation set. The attachment contributes at most $d_0+1$. If the core loses at least two from its optimum then it cannot catch up to the displayed set. If it loses one, Lemma~\ref{lem:core} forces at least two internally paired terminals. Their corresponding marks must be absent from the selected attachment, and the pair-deletion data give contribution at most $d_0$. In the singleton case any such paired terminal forbids the entire attachment. This also cannot catch up. Therefore every maximum dissociation set of $G$ uses the unique core optimum and avoids all marks. Its induced parts have no cross edges and the core has internal independence $3k$.

It follows that
\begin{equation}\label{eq:assembled}
\begin{split}
 n&=10k-3+u+m,\\
 d&=6k+d_0,\qquad b=3k+b_0,\\
 a&\geq 6k-3+u+a(F).
\end{split}
\end{equation}
For the last inequality take $U$, all the middle vertices together with the optional left vertex, and an independent optimum of $F$. There is no cross edge because the cross edges have tails at terminals in $B$.

\subsection{All orders and the remaining small graphs}

For each residue class modulo ten use the parameters in Table~\ref{tab:residues}, starting with $k=1$. By \eqref{eq:assembled}, the gap is at least $3k-3+u+a(F)-b_0$. Its first value for each residue is in the table and agrees with the upper bound of Lemma~\ref{lem:upper}. On incrementing $k$, the order increases by ten and both bounds increase by three. Thus the bound is attained throughout each progression.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\hline
Residue & $u$ & $m$ & First order & First gap\\
\hline
0&1&12&20&5\\
1&1&13&21&5\\
2&0&15&22&5\\
3&1&15&23&6\\
4&1&16&24&6\\
5&0&8&15&3\\
6&1&8&16&4\\
7&1&19&27&7\\
8&0&1&8&1\\
9&1&1&9&2\\
\hline
\end{tabular}
\caption{Repeating constructions attain the bound for all listed starting orders and every increment by ten.}\label{tab:residues}
\end{table}

The only remaining orders $n\geq6$, other than the already treated order seven, are $6,10,11,12,13,14,17$. Appendix~\ref{app:lists} gives explicit bipartite graphs for these orders. The same exhaustive subset method gives:
\begin{center}
\begin{tabular}{r|rrrrrrr}
$n$&6&10&11&12&13&14&17\\
$a$&3&5&6&6&7&8&9\\
$d$&4&6&7&8&8&9&10\\
$b$&2&3&4&4&4&5&5\\
$g$&1&2&2&2&3&3&4
\end{tabular}
\end{center}
The graph-validation checks give two-connectivity, bipartiteness and the degree conditions. These values attain the upper bound. All orders are accounted for, proving Theorem~\ref{thm:main}, including bipartite attainment. The progression $n=10k-1$ meets the unrounded inequality $10g+7=3n$ exactly. Nothing here asserts analogous sharp attainment in the cubic-only subclass.

\section{Once-subdivided graphs}

The following structural formula for another class of graphs is independent of the repeating construction.

\begin{theorem}\label{thm:subdivision}
Let $H$ be a simple graph all of whose degrees lie in $\{2,3\}$, with $m=|E(H)|$, and let $G$ be obtained by subdividing each edge once. Call a collection admissible if it consists of pairwise vertex-disjoint induced paths of positive length in $H$ with degree-two ends and degree-three internal vertices, and with no edges in $H$ between distinct paths. Degrees here are taken in $H$. Let $r$ be the maximum cardinality of an admissible collection, and $L$ its minimum total number of edges over collections of size $r$, counting the empty collection with length zero. Then
\[
 \alpha(G)=m,\qquad \diss(G)=m+r,\qquad b(G)=m-L,\qquad g(G)=L.
\]
\end{theorem}

\begin{proof}
Call the original vertices old and the inserted vertices new. The $m$ new vertices are independent. If an independent set selects the old vertex set $X$, the new vertices on every edge incident with $X$ are forbidden. Minimum degree two gives at least $|X|$ such incident edges by counting incidences at $X$ with multiplicity at most two per edge. Hence the independence number is $m$.

For a dissociation set with fixed old vertices $X$, optimize the selected new vertices. Include every new vertex on an edge disjoint from $X$ and none on edges internal to $X$. For each old vertex in $X$ with an outside neighbor, include exactly one new vertex on a corresponding crossing edge. These choices do not interfere. They are necessary for optimality at fixed $X$, since a free new vertex or an unused crossing choice could otherwise be added. The number of induced edges at such an optimum equals the number of vertices of $X$ with an outside neighbor.

Writing $q_v=\deg_H(v)-\deg_{H[X]}(v)$, each component $C$ of $H[X]$ contributes to the selected cardinality, relative to $m$, the quantity
\[
 \phi(C)=|V(C)|-|E(C)|-\sum_{v\in C}\max(0,q_v-1).
\]
Indeed the forbidden new vertices are those on internal edges and the unchosen crossing edges. The contribution $\phi(C)$ is at most one, with equality exactly for a tree whose vertices have at most one neighbor outside it. Such a component cannot be a singleton, since host minimum degree is two. Its leaves have degree two in $H$. Dropping a nonpositive-contribution component and reoptimizing new vertices cannot decrease selected size and cannot increase the induced edge count. Other components have no edges to it, so their contributions are unchanged.

For a positive tree, choose two distinct host-degree-two vertices at \emph{minimum distance within the tree among all such pairs}. Their connecting tree path contains no internal host-degree-two vertex; since the tree is an induced component of $H[X]$, the path is induced in $H$. Consequently it is admissible and has contribution one. To bound the induced-edge count after replacement, write $s$ for the number of tree-degree-three vertices and $t$ for the number of tree-degree-two vertices having host degree three. The tree has $s+2$ leaves. Its vertices with outside neighbors are exactly those leaves and the $t$ vertices. The replacement path has at most $s+t$ internal vertices, each of host degree three, plus its two ends. Each path vertex has precisely one outside neighbor after replacement. Thus the number of induced edges at the optimized choice of new vertices cannot increase. Distinct original components remain nonadjacent. This closest-pair condition is essential: an arbitrary pair of degree-two vertices could have another such vertex internally on the path.

Starting with a maximum dissociation set that minimizes the induced-edge count, the preceding reductions therefore yield an admissible path collection without decreasing size or increasing edge count. Conversely, for the union of any admissible collection, the optimal new-vertex choice contributes one unit beyond $m$ per path and one induced edge per selected old vertex. Maximizing the number of paths gives $d=m+r$, and minimizing their total length then gives the least possible induced edge count $r+L$. Subtract this from $d$ to obtain $b=m-L$ and $g=L$.
\end{proof}

\begin{corollary}
Nesting holds in $G$ if and only if every component of $H$ contains at most one degree-two vertex. If precisely one component contains two degree-two vertices and all other components contain at most one each, then the deficit equals the distance between the two vertices in $H$.
\end{corollary}
\begin{proof}
If a component contains at least two degree-two vertices, choose a closest pair in that component and a shortest path between them. The path is induced and all internal vertices have degree three. Thus an admissible nonempty collection exists and $g>0$. Conversely each admissible path requires two distinct host-degree-two vertices in a component. With precisely one possible pair, exactly one path is feasible in a maximum collection and its minimum length is the pair's distance.
\end{proof}

The formula was checked on the one hundred connected hosts of orders three through eight in the supplied finite data, by separately optimizing the subdivision graph and enumerating induced-path packings in the host. An independent audit compared the formula on 2,341 host classes of orders three through eleven (including 282 disconnected classes), with direct whole-subdivision containment tests through order eight. The proof is independent of these finite stress tests.

\section{Evidence, limitations and reproducibility}

The all-orders construction uses finite exact data as explicit proof obligations, not as evidence for an extrapolation. The separate degree-two-pair structural result has a paper proof. The companion data provide all attachment graphs and remaining small witnesses; they can be verified without rediscovering them. The broader archived programs and numerical outputs include the census, direct subset checks, histogram checks, construction code and boundary-state stress tests. The ancillary directory supplied with this draft contains the essential attachment and small-graph input data, the direct subset checker, the independent component-recurrence check and the expected exact local output. The broader census and stress-test files remain separately archived and are not part of this ancillary package. The independent audit additionally used a different containment optimization and finite bipartite side-selection verification. Separate Lean checks formalize the universal upper-bound argument, including exact finite optimum definitions, the induced-set half-independence bound, edge-incidence counting, the integer-floor consequence and the exceptional order-seven argument. The all-orders attainment construction, local finite obligations and once-subdivision theorem are not fully formalized in Lean. Other archived finite checks do not substitute for those outstanding components.

The cited prior work and bounded literature searches do not certify priority. The strongest candidate contribution is the exact all-order extremal deficit, including bipartite attainment, together with the once-subdivided identity. The elementary $C_6$ example and the isolate-based tie-break have prior context. No claim is made that the full range of extremal constructions has been classified.

\paragraph{AI assistance.}
I designed the AI orchestration, including the research instructions and verification workflow. OpenAI GPT models contributed to the mathematical arguments, computational checks, manuscript preparation and Lean formalization. Separate AI-assisted reviewers checked the arguments and evidence.

\appendix
\section{Explicit finite edge lists}\label{app:lists}

For independent verification the full lists are reproduced here. Number vertices from $0$ to $m-1$ (or $0$ to $n-1$ for the small graphs). In each attachment row the first four numbers are $m,p_1,p_2,p_3$, then the unordered edge pairs $v$--$w$. In each small row the first number is the graph order, followed by edge pairs. Long rows below continue on the next display line, with an indented continuation. The companion machine-readable files put each graph on a single line.

\subsection{Attachments}
\begin{verbatim}
1 0 0 0
8 2 3 4 0-5 0-6 1-5 1-7 2-6 2-7 3-6 4-7
12 3 4 6 0-7 0-9 0-11 1-7 1-10 1-11 2-8 2-9 2-11 3-8 4-8 5-9 5-10 6-10
13 5 6 7 0-8 0-11 1-8 1-12 2-9 2-10 3-9 3-11 4-9 4-12 5-10 6-10 7-11 7-12
15 5 6 7 0-9 0-10 0-14 1-9 1-11 2-9 2-13 3-10 3-12 3-14 4-10 4-12 5-11 5-14
    6-12 7-13 8-11 8-13
16 6 7 9 0-10 0-14 1-10 1-15 2-11 2-12 3-11 3-13 4-11 4-15 5-12 5-13 6-12
    7-13 8-14 8-15 9-14
19 8 9 11 0-8 0-9 0-12 1-10 1-11 1-16 2-10 2-13 2-17 3-12 3-13 3-16 4-14 4-15
    4-17 5-14 5-17 5-18 6-15 6-16 6-18 7-15 7-18
\end{verbatim}

\subsection{Small witnesses}
\begin{verbatim}
6 0-3 0-4 1-3 1-5 2-4 2-5
10 0-5 0-7 0-9 1-5 1-7 2-6 2-8 2-9 3-6 3-8 4-7 4-8 4-9
11 0-6 0-9 1-6 1-10 2-7 2-9 3-7 3-10 4-8 4-9 5-8 5-10
12 0-6 0-7 1-6 1-8 2-7 2-9 3-8 3-10 4-9 4-11 5-10 5-11
13 0-7 0-10 1-7 1-11 1-12 2-8 2-9 2-12 3-8 3-9 4-8 4-10 4-12 5-9 5-11 6-10
    6-11
14 0-8 0-10 1-8 1-11 2-9 2-12 3-9 3-13 4-10 4-12 5-10 5-13 6-11 6-12 7-11
    7-13
17 0-9 0-11 0-12 1-9 1-12 2-10 2-12 2-16 3-10 3-15 3-16 4-11 4-13 5-11 5-14
    6-13 6-14 6-16 7-13 7-15 8-14 8-15
\end{verbatim}

\section*{Public Lean source and mechanical verification}
The companion contains 10 named theorem statements, with precise hypotheses and limitations in its repository. The immutable \href{https://github.com/ZackaryLoevseth/q582-dissociation-nesting-lean/tree/9bdb7d9fc1eb8701c0aefe279a3f3b8dc09334bc}{Lean source} and \href{https://github.com/ZackaryLoevseth/q582-dissociation-nesting-lean/actions/runs/52159103458}{full mechanical preflight run} give the exact verification record. The formalization covers only its stated components, not the entire manuscript.

\end{document}